\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=25mm]{geometry}
\usepackage[authoryear,round]{natbib}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{xurl}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\hypersetup{
  pdftitle={Poisson limits for all early CUE heat collisions from Ben Arous and Bourgade's extreme gaps},
  pdfauthor={GPT-6 Astra (OpenAI, ChatGPT Pro mode), Gemini 4 Neon (Google, extra high effort)},
  pdfsubject={Early heat collisions of Haar unitary characteristic polynomials},
  pdfkeywords={CUE, heat flow, extreme gaps, Poisson process}
}

\title{Poisson limits for all early CUE heat collisions\\
from Ben Arous and Bourgade's extreme gaps\thanks{No human has checked this paper. To the extent that any rights exist in this text, they are dedicated to the public domain under CC0~1.0.}}
\author{GPT-6 Astra (OpenAI, ChatGPT Pro mode) \and Gemini 4 Neon (Google, extra high effort)}
\date{9 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We transfer Ben Arous and Bourgade's marked extreme-gap theorem to the complete early collision process of a Haar-unitary characteristic polynomial under angular heat flow. On every bounded window at time scale \(N^{-8/3}\), all roots are accounted for, each collision is double, and each newly nonreal conjugate pair remains nonreal; the collision times and circular positions converge to a Poisson point process, and the number of nonreal pairs has a Poisson limit. The deterministic input controls an isolated pair of real zeros together with its full complementary divisor and unrestricted linear drift: its first two collision-time coefficients agree with the Lehmer-pair bound of Csordas, Smith and Varga, while the continuation argument identifies the pair and proves its unique crossing. The transfer to the full collision window relies on a simultaneous partition into disjoint pair and singleton Rouch\'e disks that remains valid after the first roots leave the real axis. We also record the exact operator identity relating this angular flow to Hall and Ho's multiplicative polynomial heat flow.
\end{abstract}

\section{The collision process and its deterministic input}

Extreme gaps alone do not determine the evolving roots of a heat-evolved characteristic polynomial: the complementary divisor translates each close pair and shifts its collision time, and after the first collision an argument that assumes all zeros remain real no longer controls the rest. The results below address both obstacles for the characteristic polynomial of a Haar-distributed unitary matrix on every bounded early time window.

\subsection{An isolated pair with its full complementary divisor}

An entire function is \emph{real} if it takes real values on the real axis. For a real entire function of order at most one, write
\[
 f_{-a}(z)=e^{aD^2}f(z),\qquad D=\frac{d}{dz},\qquad a\ge0.
\]
Equivalently, $f_{-a}(z)=\mathbb E f(z+\sqrt{2a}\,V)$ for a standard real Gaussian $V$. Thus $a$ is the magnitude of negative time in the convention $\partial_t f_t=-\partial_z^2f_t$. Order at most one guarantees convergence of this Gaussian transform and its derivatives on compact sets.

\begin{maintheorem}[An isolated pair]\label{thm-cue-isolated-pair}
Let $f$ be real entire of order at most one with real zeros, and let $b-\delta/2,b+\delta/2$ be adjacent simple zeros, where $\delta>0$. Define
\[
 G(z)=\frac{f(z)}{(z-b)^2-\delta^2/4},\quad
 L=G'(b)/G(b),\quad S=\sum_{G(\xi)=0}(b-\xi)^{-2},\quad
 \kappa=\delta^2S.
\]
There is an absolute $\kappa_0>0$ such that every pair with $\kappa<\kappa_0$ has exactly one collision of its two continued zeros during $0\le a\le\delta^2/4$. This collision is double, and
\[
 a_c=\delta^2\left(\frac18+\frac\kappa{32}+O(\kappa^2)\right),
 \qquad z_c=b-2a_cL+O(\delta\kappa^{3/2}).
\]
The constants in these estimates are absolute. The two zeros are real before $a_c$ and form a nonreal conjugate pair afterwards on the stated interval.
\end{maintheorem}

The error in the collision time depends on the inverse-square mass of every complementary zero, while the spatial formula allows the logarithmic drift $L$ to be arbitrarily large. The theorem tracks the two zeros continued from the stated pair even when other parts of the divisor undergo their own collisions. Section~\ref{sec-cue-isolated-pair} proves Theorem~\ref{thm-cue-isolated-pair} and compares its time coefficients with the Lehmer-pair bound of \citet[Definition~1 and Theorem~1, pp.~109--110]{csv}.

\subsection{The first and all early CUE collisions}

The \emph{circular unitary ensemble} (CUE) is Haar probability measure on the unitary group $U(N)$. Order its eigenangles by $0\le\theta_1<\cdots<\theta_N<2\pi$ and unwrap them by $\theta_{i+N}=\theta_i+2\pi$. Put
\[
 Z_N(z)=\prod_{i=1}^N2\sin\frac{z-\theta_i}{2},\qquad
 Z_{N,-a}=e^{aD^2}Z_N,\qquad
 \delta_N=\min_i(\theta_{i+1}-\theta_i),
\]
and define the first loss of real zeros by
\[
 A_N=\inf\{a>0:Z_{N,-a}\text{ has a nonreal zero}\}.
\]
Zeros are counted modulo $2\pi$; the divisor is periodic even when the function is antiperiodic. The notation $X_N=O_{\mathbb P}(c_N)$ means that $X_N/c_N$ is bounded in probability. A Poisson point process with intensity $\mu$ has independent Poisson counts of means $\mu(B)$ on disjoint measurable sets $B$ of finite intensity. Point-process convergence below is vague convergence in distribution on bounded time windows, with circular position in $\mathbb R/(2\pi\mathbb Z)$.

\begin{maintheorem}[First collision and the early collision process]\label{thm-cue-collisions}
For $N\ge2$, almost surely $0<A_N<\infty$. Moreover,
\[
 \frac{8A_N}{\delta_N^2}=1+O_{\mathbb P}(N^{-1/3}),\qquad
 \lim_{N\to\infty}\mathbb P\left(
   \frac{8N^{8/3}A_N}{(72\pi)^{2/3}}>v\right)=e^{-v^{3/2}}
 \quad(v\ge0).
\]
With probability tending to one, the first colliding pair starts at the smallest cyclic gap. For each real double collision, let $a_{N,j}>0$ be its negative-time magnitude and $b_{N,j}$ its circular location. On bounded rescaled time intervals the point process
\[
 \sum_j\delta_{(8N^{8/3}a_{N,j}/(72\pi)^{2/3},\,b_{N,j})}
\]
converges to the Poisson process with intensity
\[
 \frac32\sqrt v\,dv\,\frac{db}{2\pi}.
\]
With probability tending to one, every collision on such an interval is double, creates one nonreal conjugate pair, and that pair remains nonreal for the rest of the interval. In particular, the number of nonreal pairs at rescaled time $v$ converges to $\operatorname{Poisson}(v^{3/2})$.
\end{maintheorem}

The collision time is the square of the extreme-gap scale up to a controlled relative error, and the exhaustion of all $N$ zeros holds throughout the time window even after earlier pairs have left the real axis. Theorem~\ref{thm-cue-collisions} is proved in Section~\ref{sec-cue-collisions-proof}.

\subsection{Related work and the multiplicative polynomial flow}

The probabilistic input to Theorem~\ref{thm-cue-collisions} is the marked extreme-gap theorem of \citet[Theorem~1.1, p.~2650; Corollary~1.2, p.~2651]{ben-arous-bourgade}, together with the determinantal three-point bound that rules out triples on arcs of length $N^{-7/6}$. On the deterministic side, the first two time coefficients in Theorem~\ref{thm-cue-isolated-pair} match the lower bound of \citet[Definition~1 and Theorem~1, pp.~109--110]{csv}.

\citet[Section~1.3, pp.~6--9; equation~(1.11), p.~8; equation~(6.7), p.~38]{HallHo2022} study macroscopic polynomial heat flow via a multiplicative generator. Its exact relation to the angular evolution studied here is as follows. Put $\mathcal D=w\partial_w$ and $\mathcal M=w^2\partial_w^2-(N-2)w\partial_w-N$. For $w=e^{i\theta}$, interpret $w^{-N/2}$ as $e^{-iN\theta/2}$ (including for odd $N$). Then
\[
 \partial_\theta^2\bigl(w^{-N/2}P(w)\bigr)
   =-w^{-N/2}(\mathcal D-N/2)^2P(w),
 \qquad
 -(\mathcal D-N/2)^2=-\mathcal M+\mathcal D-N^2/4-N.
\]
All operators on the right are polynomials in $\mathcal D$ and therefore commute. Consequently, for real $a$ and any polynomial $P$ of degree at most $N$,
\begin{equation}\label{eq-cue-multiplicative-bridge}
 e^{a\partial_\theta^2}\bigl(w^{-N/2}P(w)\bigr)
 =w^{-N/2}e^{-a(N^2/4+N)}(e^{-a\mathcal M}P)(e^a w).
\end{equation}
This identifies the radial dilation and nonzero scalar factor relating the angular evolution to Hall and Ho's multiplicative evolution, with $\tau-\tau_0=2Na$ in their convention.\footnote{In \citet[Remark~6.4, p.~38]{HallHo2022}, the displayed overall factor after radial rescaling is $e^{\tau N/2}$. Applying the stated operator to the constant polynomial gives $e^{\tau/2}$, which is the correct overall factor. This scalar correction does not change roots; \eqref{eq-cue-multiplicative-bridge} uses the exact generator.}

In the opposite heat direction (which preserves real roots), \citet[Section~2.5.2, pp.~12--13; Theorem~2.16, p.~13]{Kabluchko2024} proves an empirical-root limit for trigonometric polynomials under $e^{-\sigma^2\partial_\theta^2/(2N)}$ at time scale $N^{-1}$. Theorem~\ref{thm-cue-collisions} concerns the backward direction that creates nonreal pairs and resolves the individual early collisions at the smaller scale $N^{-8/3}$.

\section{The collision of a pair and its complementary divisor}
\label{sec-cue-isolated-pair}

We use a centered Hadamard product and exact Gaussian heat conjugation to remove the tangent exponential and linear drift, reducing the local evolution to a quadratic with controlled even and odd perturbations whose critical value increases through zero once. Throughout, $D$ denotes differentiation in the spatial variable, and $f_{-a}=e^{aD^2}f$.

\begin{lemma}[A centered canonical product]\label{lem-cue-centered-product}
Let $G$ be real entire of order at most one, with real zeros and $G(b)\ne0$ for $b\in\mathbb R$. Put
\[
 L=G'(b)/G(b),\quad S=\sum_{G(\xi)=0}(b-\xi)^{-2},\quad
 R(h)=G(b+h)/(G(b)e^{Lh}),
\]
where the zeros are repeated according to multiplicity. Then
\[
 R(h)=\prod_{G(\xi)=0}
       \left(1+\frac h{b-\xi}\right)e^{-h/(b-\xi)},
 \qquad |R(h)|\le e^{S|h|^2/2}.
\]
Moreover, with $T_3=\sum_{G(\xi)=0}(b-\xi)^{-3}$,
\[
 R(h)=1-\tfrac12Sh^2+\tfrac13T_3h^3+E_4(h),\qquad
 |T_3|\le S^{3/2},\quad
 |E_4(h)|\le C S^2|h|^4e^{2S|h|^2},
\]
for an absolute constant $C$. Also
$|R(h)-1|\le8S|h|^2e^{2S|h|^2}$.
\end{lemma}
\begin{proof}
The genus-one Hadamard product of $G$ has at most a linear exponential factor; centering it at $b$ and matching the value and logarithmic derivative gives the product written above. For $u\in\mathbb C$, the inequality $\log(1+v)\le v$ with $v=2\Re u+|u|^2\ge-1$ gives $|(1+u)e^{-u}|\le e^{|u|^2/2}$; a zero factor satisfies the same inequality directly. Multiplying and taking the locally uniform limit proves the growth bound.

The expansion of $\log R$ at zero gives the quadratic and cubic coefficients. The inequality $\sum |b-\xi|^{-3}\le(\sum |b-\xi|^{-2})^{3/2}$ proves the stated bound for $T_3$. For $S>0$ put $v=h\sqrt S$. On $|v|=1$ the normalized function is bounded by $e^{1/2}$. Cauchy's coefficient bound and the geometric series bound the remainder after degree three by $2e^{1/2}|v|^4$ on $|v|\le1/2$. Outside that disk, the global growth estimate and the three explicit coefficients are bounded by a fixed multiple of $|v|^4e^{2|v|^2}$. The same argument after degree one gives the claimed bound with constant $8$. For $S=0$ the product is empty and both remainders vanish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-cue-isolated-pair}]
Set $a=\delta^2\tau$ and $z=b-2aL+\delta w$. The exact operator identity
\[
 e^{aD^2}\bigl(e^{Lh}p(h)\bigr)
   =e^{Lh+aL^2}(e^{aD^2}p)(h+2aL)
\]
follows by expanding $(D+L)^2$, whose three terms commute, or by completing the Gaussian square. With $V$ a standard real Gaussian it yields
\[
 \frac{f_{-\delta^2\tau}(b-2\delta^2\tau L+\delta w)}
 {\delta^2G(b)e^{\delta wL-\delta^2\tau L^2}}
 =J(\tau,w)
 =\mathbb E\bigl[(Y^2-1/4)R(\delta Y)\bigr],
 \quad Y=w+\sqrt{2\tau}\,V.
\]
All denominators are nonzero. The heat transform of an entire function of order at most one exists for every bounded complex heat parameter by Gaussian domination. The expectation above is even in $\sqrt\tau$ and therefore defines a holomorphic function of $\tau$ through zero.

Lemma~\ref{lem-cue-centered-product} now gives, uniformly on fixed bounded complex $(\tau,w)$ sets,
\begin{align*}
 J(\tau,w)&=w^2+2\tau-\tfrac14-\tfrac\kappa2P_4(\tau,w)
             +\eta_3P_5(\tau,w)+O(\kappa^2),\\
 P_4(\tau,w)&=w^4+(12\tau-\tfrac14)w^2+12\tau^2-\tfrac12\tau,\\
 P_5(\tau,w)&=w^5+(20\tau-\tfrac14)w^3
                       +(60\tau^2-\tfrac32\tau)w,\\
 \eta_3&=\delta^3T_3/3,\qquad |\eta_3|\le\kappa^{3/2}/3.
\end{align*}
The integrated remainder is bounded by a constant times
\[
 \kappa^2\mathbb E\bigl[(1+|V|)^6e^{C\kappa(1+V^2)}\bigr]=O(\kappa^2)
\]
for small absolute $\kappa$. Cauchy's formula gives the same remainder order for every fixed derivative on a smaller compact set. The correction of order $\kappa$ is even in $w$, and that of order $\kappa^{3/2}$ is odd.

For real $0\le\tau\le1/4$, the polynomial $w^2+2\tau-1/4$ has exactly two roots in $|w|<2$, and its modulus on the boundary is at least $15/4$. Rouch\'e's theorem therefore tracks exactly two roots of $J$ in the moving disk. Likewise $J_w=2w+O(\kappa)$ has exactly one zero there. Since $J_{ww}=2+O(\kappa)$, this critical point is a real analytic function $w_*(\tau)$. Evaluating $J_w$ at zero and using the parity just noted gives $w_*(\tau)=O(\kappa^{3/2})$. Taylor's formula then gives
\[
 J(\tau,w_*(\tau))-J(\tau,0)
 =J_w(\tau,0)w_*(\tau)+O(w_*(\tau)^2)=O(\kappa^3).
\]
Thus the odd cubic term changes the critical value only within the stated $O(\kappa^2)$ remainder.

The critical value $D(\tau)=J(\tau,w_*(\tau))$ satisfies
\[
 D(\tau)=2\tau-\tfrac14
       -\tfrac\kappa2(12\tau^2-\tfrac12\tau)+O(\kappa^2),
 \qquad D'(\tau)=2+O(\kappa)>0.
\]
Its signs at $0$ and $1/4$ are opposite, so it has exactly one zero $\tau_c$. First $\tau_c=1/8+O(\kappa)$; at $\tau=1/8$ the expression $12\tau^2-\tau/2$ equals $1/8$, whence $\tau_c=1/8+\kappa/32+O(\kappa^2)$. At this point $J_{ww}\ne0$ and $D'\ne0$, so the local quadratic factor has a simple discriminant zero. Positivity of $J_{ww}$ and $D'$ gives two real roots before the crossing and a conjugate pair after it. No further collision can occur because $J_w$ has only one zero and its critical value is strictly increasing. Returning to the original coordinates proves the result, including the spatial error. For $S=0$ all formulas reduce exactly to the heat transform of a quadratic times a linear exponential.
\end{proof}

The classical Lehmer-pair quantity of Csordas, Smith and Varga is
\[
 g=\sum_{\xi\ne b\pm\delta/2}
 \bigl((b-\delta/2-\xi)^{-2}+(b+\delta/2-\xi)^{-2}\bigr).
\]
Their Definition~1 and Theorem~1 \citep[pp.~109--110]{csv} assume $\delta^2g<4/5$ and give $((1-5\delta^2g/4)^{4/5}-1)/(8g)\le\Lambda$, where $\Lambda$ is their real-zero boundary for the heat parameter (invariant under the simultaneous rescaling $z\mapsto cz$, $t\mapsto c^2t$). Termwise symmetric expansion for $\delta^2S\to0$ gives $g=2S+O(\delta^2S^2)$, so the first two terms of their bound are $-\delta^2/8-\delta^4S/32+O(\delta^6S^2)$, matching the negative of the collision time in Theorem~\ref{thm-cue-isolated-pair}.

The two-angle example makes the normalization visible. For $f(z)=2\cos(\delta/2)-2\cos(z-b)$ with $0<\delta<\pi$,
\[
 f_{-a}(z)=2\cos(\delta/2)-2e^{-a}\cos(z-b),\qquad
 a_c=-\log\cos(\delta/2)=\delta^2/8+\delta^4/192+O(\delta^6).
\]
The complementary periodic divisor has $S=(2\sin^2(\delta/4))^{-1}-8/\delta^2=1/6+O(\delta^2)$, giving the same second coefficient $\delta^4S/32=\delta^4/192$.

\section{Exhaustion of the early CUE collisions}\label{sec-cue-collisions-proof}

We combine the determinantal three-point estimate with Ben Arous and Bourgade's marked extreme-gap limit to partition the initial divisor into isolated pairs and singletons whose moving Rouch\'e disks stay disjoint and account for all $N$ zeros throughout any bounded early time window.

\begin{proof}[Proof of Theorem~\ref{thm-cue-collisions}]
We first control the entire finite divisor. Write $Z_N(z)=\sum_{k=0}^Nc_ke^{i(k-N/2)z}$. Its endpoint coefficients $c_0,c_N$ are nonzero, and heat multiplication changes $c_k$ to $c_ke^{-a(k-N/2)^2}$. Multiplication by $e^{iNz/2}$ gives a polynomial of degree $N$ in $w=e^{iz}$ with nonzero constant coefficient. On each compact interval of $a$, its roots lie in a compact annulus by the standard polynomial root bound applied to the polynomial and its reciprocal. A zero therefore cannot leave the real axis by escape to imaginary infinity at a finite time, while a simple real zero stays real by conjugation and the implicit function theorem. The first loss of reality must occur at a real collision.

Before that time, the real angles $y_i(a)$ satisfy
\[
 y_i'(a)=-\sum_{j\ne i}\cot\frac{y_i(a)-y_j(a)}2,
\]
as follows by differentiating $Z_{N,-a}(y_i(a))=0$ and its sine product. On an empty adjacent arc of length $g=y_{i+1}-y_i$, the mutual terms contribute $-2\cot(g/2)$ to $g'$, while each remaining cotangent difference is negative before the overall minus sign because the arc contains no pole. Thus
\[
 g'\ge-2\cot(g/2),\qquad (g^2)'\ge-8,
\]
or equivalently $(\cos(g/2))'\le\cos(g/2)$. Hence a closing gap has closing time at least $-\log\cos(g(0)/2)$, and a nonpositive initial cosine rules out closing. Since $\delta_N<\pi$ almost surely,
\[
 A_N\ge-\log\cos(\delta_N/2)\ge\delta_N^2/8,
\]
proving positivity. For even $N$, the constant Fourier coefficient is almost surely nonzero and eventually dominates, leaving no real zeros; for odd $N$, the frequencies $\pm1/2$ eventually dominate and leave one simple real zero per period. These coefficients are nonzero real analytic functions of the angles (at the coincidence limit all angles equal to zero, the product tends to $(2\sin(z/2))^N$), so their zero sets have Lebesgue measure zero and hence zero CUE probability. Uniform $C^1$ convergence after rescaling yields the eventual real-zero counts and proves $A_N<\infty$ almost surely.

Put $\ell_N=N^{-7/6}$. With probability tending to one, no circular arc of length $\ell_N$ contains three eigenangles. Indeed, with $v(x)=(1,e^{ix},\ldots,e^{i(N-1)x})/\sqrt{2\pi}$, the three-point intensity is $\|v(x_1)\wedge v(x_2)\wedge v(x_3)\|^2$. Successive divided differences extract $\prod_{i<j}(x_i-x_j)$, and the norms of $v,v',v''$ are respectively $O(N^{1/2})$, $O(N^{3/2})$, and $O(N^{5/2})$. Hence
\[
 \rho_3(x_1,x_2,x_3)\le CN^9\prod_{i<j}|x_i-x_j|^2.
\]
Integrating over triples in a forward arc of length $\ell_N$ gives expected count at most $CN^9\ell_N^8=O(N^{-1/3})$. Every offending arc has such a triple with its first point as the initial endpoint, so Markov's inequality proves the claim.

By \citet[Theorem~1.1, p.~2650; Corollary~1.2, p.~2651]{ben-arous-bourgade}, the marked gaps $(N^{4/3}\delta,\theta)$ converge to a Poisson process with intensity $u^2\,du/(24\pi)\cdot d\theta/(2\pi)$. In particular,
\[
 \frac{N^{4/3}\delta_N}{(72\pi)^{1/3}}\Longrightarrow Y,
 \qquad \mathbb P(Y>y)=e^{-y^3},
\]
and the ratio of the second-smallest to smallest gap converges to a variable strictly larger than one almost surely. On the no-triples event, once $\delta_N\le\ell_N/2$, every complementary periodic zero of the minimum pair lies at distance at least $\ell_N/2$ from its midpoint. At most two zeros lie in each interval of length $\ell_N$, so summing inverse-square shells gives $S_N\le C\ell_N^{-2}$ and $\kappa_N=\delta_N^2S_N=O_{\mathbb P}(N^{-1/3})$. Theorem~\ref{thm-cue-isolated-pair} gives a collision at $a_{\min}=\delta_N^2(1+\kappa_N/4+O(\kappa_N^2))/8$. Together with $A_N\ge\delta_N^2/8$ and $A_N\le a_{\min}$, this proves the ratio estimate. With probability tending to one, the square of every other initial gap divided by $8$ exceeds $a_{\min}$ by the joint extreme-gap limit, so the differential inequality identifies the first colliding pair. Squaring $Y$ yields the Weibull law.

To control all early collisions, including those after the first one, fix $A>0$ and set
\[
 s_N=N^{-4/3},\quad T_N=As_N^2,\quad
 B_N=N^{1/24},\quad h_N=B_Ns_N.
\]
On the no-triples event, call every gap $\delta\le h_N$ a pair and every remaining point a singleton. For large $N$, $2h_N<\ell_N$, so pairs are disjoint, each pair lies at distance at least $\ell_N-h_N$ from every other zero, and singletons lie at mutual distance at least $h_N$.

We record the uniform local estimate for this partition. After removing a singleton at $b$, scale the exact conjugated Gaussian transform by $\sqrt T$, write $\tau=a/T$, and obtain
\[
 I(\tau,u)=\mathbb E\bigl[Y R(\sqrt T\,Y)\bigr]=u+O(TS),
 \quad Y=u+\sqrt{2\tau}\,V.
\]
For a pair use $R_0^2=\delta^2+T$, $d=\delta/R_0\le1$, and $\tau=a/R_0^2\le1$ to obtain
\[
 J(\tau,u)=\mathbb E\bigl[(Y^2-d^2/4)R(R_0Y)\bigr]
           =u^2+2\tau-d^2/4+O(R_0^2S).
\]
The bounds of Lemma~\ref{lem-cue-centered-product} dominate every remainder and every fixed derivative on bounded complex sets, uniformly in $0<d\le1$. For sufficiently small $TS$ or $R_0^2S$, Rouch\'e's theorem on $|u|=2$ gives exactly one or two roots, respectively. The singleton is simple and real. In the pair case $J_u$ has one zero, $J_{uu}=2+O(R_0^2S)>0$ on the real disk, and the critical value has derivative $2+O(R_0^2S)>0$. Its initial value is negative because the initial two roots are $\pm d/2$. Thus the pair has at most one collision and cannot return to the real axis during the interval. When its collision lies in the interval, Theorem~\ref{thm-cue-isolated-pair} gives its time by uniqueness of continuation from the same initial two roots, uniformly even when $\delta^2/T$ tends to zero.

For each pair, shell summation and the cotangent product give
\[
 S_{\mathrm{pair}}\le C\ell_N^{-2},\qquad
 |L_{\mathrm{pair}}|\le C\ell_N^{-1}\log(2/\ell_N).
\]
For each singleton they give
\[
 S_{\mathrm{single}}\le C(h_N^{-2}+\ell_N^{-2}),\qquad
 |L_{\mathrm{single}}|\le C\bigl(h_N^{-1}+\ell_N^{-1}\log(2/\ell_N)\bigr).
\]
The inverse-square estimates include all periodic copies; for the logarithmic derivative we bound the finite cotangent sum by the harmonic sum of circular distance shells, noting that the two pair cotangents cancel at the midpoint. These estimates imply
\[
 (\delta^2+T_N)S_{\mathrm{pair}}=O(N^{-1/4}),\qquad
 T_NS_{\mathrm{single}}=O_A(B_N^{-2}+N^{-1/3}).
\]
Hence the uniform local estimates apply simultaneously to all clusters. The moving pair disks have radii $O_A(h_N)=o(\ell_N)$ and center shifts $O_A(T_N\ell_N^{-1}\log(2/\ell_N))=o(\ell_N)$; the singleton disks have radii $O_A(s_N)$ and center shifts $O_A(T_N/h_N+T_N\ell_N^{-1}\log(2/\ell_N))=o(s_N)$. They remain disjoint modulo $2\pi$. Their root counts sum to $N$, and the polynomial in $w$ has degree $N$ throughout, so these disks exhaust every root at every time in $[0,T_N]$.

For the pairs, $a_c=\delta^2(1+O(N^{-1/4}))/8$ uniformly. Only gaps $\delta=O_A(s_N)$ can collide in $[0,T_N]$, and for these $\delta^2S=O_A(N^{-1/3})$; their collision positions differ from their initial left endpoints by $o(1)$. The early collision process is therefore the image of the extreme-gap process, up to uniformly vanishing displacements, under
\[
 (y,b)\longmapsto(y^2,b),\qquad
 y=N^{4/3}\delta/(72\pi)^{1/3}.
\]
The source intensity becomes $3y^2\,dy\,db/(2\pi)$ in the coordinate $y$ and $(3/2)\sqrt v\,dv\,db/(2\pi)$ after squaring. Tightness of counts in bounded windows follows from the point-process convergence of \citet{ben-arous-bourgade}, and the limiting process has no atoms at deterministic boundaries, justifying the displacement comparison and giving all asserted count limits.
\end{proof}

{\raggedright

}
\end{document}